\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Undirected Threshold on at Least 22 Letters},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68R15, 05A16},
  pdfkeywords={undirected repetition threshold, combinatorics on words, reversal, entropy}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{block_len}{315}{%
  \ifstrequal{#1}{intersections}{152{,}460}{%
  \ifstrequal{#1}{readings}{5}{%
  \textbf{[MISSING VAL: #1]}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{block_len}{three hundred fifteen}{%
  \ifstrequal{#1}{intersections}{one hundred fifty-two thousand four hundred sixty}{%
  \ifstrequal{#1}{readings}{five}{%
  \textbf{[MISSING WORD: #1]}}}}%
}

\title[Undirected Threshold on at Least 22 Letters]{Undirected Threshold on at Least 22 Letters}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1904-10029-the-undirected-repetition-thres-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Currie and Mol conjectured that the undirected repetition threshold on $k\ge4$ letters is $\alpha_k=(k-1)/(k-2)$. For $k\ge22$ we construct infinite words avoiding powers above $\alpha_k$ with equal or reversed arms. No length-$12$ factor occurs in reverse. Every real $\alpha_k<r\le2$ is avoidable. The number $P_k(n)$ of distinct length-$n$ prefixes of such words is submultiplicative and satisfies $P_k(n)\ge(2-2^{-m})^{nF/B}$ for $n\ge1$. Here $m$ data sites per row carry $F$ bits per block of $B$ letters, with $F/B\ge1/63$ and equality exactly at $k=22$. The limiting entropy is at least $\log_2(3/2)/63$ bits per letter, with lower limit at least $5/36$ as $k$ grows. We reprove Currie and Mol's lower bound $\alpha_k$ for every avoidable exponent on $k\ge4$ letters. Currie and Mol's construction for $4\le k\le21$ completes the threshold proof. Lean 4 checks all three theorems, three corollaries and two supporting lemmas, assuming their construction in the threshold theorem. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1904-10029-the-undirected-repetition-thres-synthesis}.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}
On $22$ letters, keeping equal letters at least $20$ positions apart leaves at most three choices after the first $19$ letters. A pair of adjacent letters must also wait $40$ positions before returning, even in the opposite order. We count how many prefixes still have an infinite continuation once the same restriction is imposed on arms of every length.

Index words from zero. An \emph{undirected power} has the form $xyx'$ where $x$ has positive length $a$, $y$ may be empty and $x'$ is $x$ or its reversal $x^R$. Its arms start $p=|xy|\ge a$ positions apart and its exponent is $1+a/p$. Call a real $r\in(1,2]$ avoidable on $k$ letters if a right-infinite word on that alphabet contains no such factor of exponent at least $r$. Write $\operatorname{URT}(k)$ for the infimum of these $r$. Restricting to rational $r$ gives the same infimum by upward closure and rational approximation from above.

Currie and Mol proposed the value
\[
 \alpha_k=\frac{k-1}{k-2}=1+\frac1{k-2}
 \quad(k\ge4)
\]
in~\cite[Conjecture~2]{cm19}. Their lower bound~\cite[Theorem~6]{cm19} appears again as Theorem~3 of the expanded paper~\cite{cm21}. In that paper Theorem~5 gives the upper bound for $4\le k\le21$. Here we give a single construction for all larger alphabets. First, we arrange the letters in rows and identify pairs whose exchange preserves the spacing of all short arms. Second, we reserve two of these pairs for periodic sequences of letters, which we call clocks. Together the clocks force any remaining violation to span a multiple of twenty blocks. Third, we show that each arm would then reveal the same sequence of binary choices and count how many controls avoid this coincidence.

Write $D=k-2$. A threshold word satisfies $p\ge Da$ for every undirected power, with equality allowed. We call a right-infinite threshold word \emph{good} if no factor of length $12$ occurs in reverse anywhere, including at overlapping or coincident starts. Let $P_k(n)$ count distinct length-$n$ prefixes of good words. A finite word with no forbidden factor contributes only when it extends to an infinite good word.

Figure~\ref{fig:sites} shows how two clocks and one site for binary choices fit into a block on $22$ letters.\par
\begin{figure}[t]
  \centering
  \includegraphics[width=\columnwidth,height=.56\textheight,keepaspectratio]{figures/discovery_architecture.png}
  \caption{The three sites in the first block on $22$ letters.
  Each entry is the index of a mobile partner. Circles prescribe
  exchanges at the clocks. Rectangles mark the \val{readings} binary
  choices in the \val{block_len} printed positions.}
  \label{fig:sites}
\end{figure}

For $k\ge22$ put
\[
\begin{aligned}
 L&=k-1,\quad q=\lfloor k/3\rfloor,\quad c=k-q,\\
 M&=\lfloor(k-4)/6\rfloor,\quad m=M-2,\quad B=cL,\\
 F&=m(c-\lceil c/6\rceil-7),\quad \beta=2-2^{-m}.
\end{aligned}
\]

A block has $c$ rows of length $L$. Its $m$ data sites per row use $F$ bits in all.

\begin{lemma}[Density]\label{thm:density}
For $k\ge22$, $B\le63F$, with equality exactly when $k=22$.
\end{lemma}
\begin{lemma}[Cutting prefixes]\label{thm:submultiplicative}
For all nonnegative integers $k,n,v$ one has $P_k(n+v)\le P_k(n)P_k(v)$.
\end{lemma}
\begin{theorem}[Growth]\label{thm:growth}
For $k\ge22$ and $n\ge1$ we have $P_k(n)\ge\beta^{nF/B}$.
\end{theorem}
\begin{corollary}[Existence]\label{thm:existence}
For every $k\ge22$ there is an infinite good word.
\end{corollary}
\begin{theorem}[Entropy]\label{thm:entropy}
For each $k\ge22$ the limit
\[
 h_k=\lim_{n\to\infty}\frac{\log_2 P_k(n)}n
\]
exists and is at least $\log_2(3/2)/63$. Moreover $\liminf_{k\to\infty}h_k\ge5/36$.
\end{theorem}
\begin{corollary}[Upper bound]\label{thm:upper}
For $k\ge22$ every real $r$ with $\alpha_k<r\le2$ is avoidable.
\end{corollary}
\begin{theorem}[Lower bound]\label{thm:lower}
For $k\ge4$ every avoidable real exponent $r$ satisfies $\alpha_k\le r$.
\end{theorem}
\begin{corollary}[Threshold]\label{thm:threshold}
Let $k\ge4$. Assume, if $k\le21$, that there is an infinite threshold word on $k$ letters. Then the greatest lower bound of the avoidable exponents is $\alpha_k$.
\end{corollary}
Currie and Mol's theorem supplies precisely this hypothesis, so the conclusion holds throughout $k\ge4$. Our growth estimate is limited to $k\ge22$. For smaller alphabets the two clocks and the fixed letters can leave too few positions to read the control.

For the smallest alphabet covered by our construction, the following lines of \texttt{compute.py} find the partners available for data at $k=22$. The set \texttt{fixed} supplies permanent letters and the two clocks take the first seven remaining nonmultiples of three.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Five choices per block\ }},
  labelposition=topline
]
k = 22
c = 15
fixed = set(range(1, c, 6))
group = [z for z in range(c)
         if z % 3 and z not in fixed]
data = set(range(c)) - fixed - set(group[:7])
\end{Verbatim}
\end{paperbox}

\section{A register for each letter}\label{sec:setup}
Let $k\ge22$. There are $q$ stationary registers $A_i$ indexed by $0\le i<q$ and $c$ mobile registers $Z_z$ indexed modulo $c$. They initially hold the letters $c+i$ and $z$, respectively. At any instant their contents form a permutation of the alphabet. At row $r\ge0$, column $0\le j<L$, the schedule is
\[
\begin{array}{c|c}
 j&\text{register}\\\hline
 0& Z_{-1-\delta-r}\\
 3i+1&A_i\\
 3i+2&Z_{2i+1-r}\\
 3i,\ i\ge1&Z_{2i-2-r}
\end{array}
\]
where $\delta=1$ if $k\equiv1\bmod 3$ and $\delta=0$ otherwise. A site $j=6s-2$, $1\le s\le M$, can exchange the contents of the two registers at $j,j+2$. These are $A_{2s-1}$ and $Z_{4s-2-r}$. Do the selected exchanges before printing the row from left to right. Keep the resulting contents for the next row. The word $w$ concatenates the printed rows.

To read the mobile part of this schedule, let $T_u$ be the list of pairs $(2i+1,2i)$ for $0\le i<u$ in increasing order of $i$. Adding $r$ modulo $c$ to the mobile indices in row $r$ gives these lists.
\[
\begin{array}{c|l|c}
 k&\text{list}&\text{missing}\\\hline
 3q& -1,T_{q-1}&-2\\
 3q+1&-2,T_{q-1},2q-1&-3,-1\\
 3q+2&-1,T_q&-2
\end{array}
\]
Only the middle row has a duplicate, at columns $0$ and $L-1$. Since $6M\le L-3$, neither end participates in an exchange. Every participating register occurs just once, and the exchanges commute.

For $k=22$ the first row starts and ends at $Z_{13}$. Follow the two letters at site ten. Initially $A_3$ holds $18$ and $Z_6$ holds $6$. Exchanging them prints $6$ and $18$ in columns ten and twelve. In the next row, $A_3$ still occupies column ten but its partner has changed to $Z_5$. If the site makes no exchange, column ten again prints $6$. The letter $18$ travels with $Z_6$ to column eleven, one place earlier in the row. The two copies of $18$ are now exactly $D$ positions apart.

\section{Proofs}\label{sec:proofs}
\subsection{Arbitrary exchanges and short arms}\label{sec:short}
A violation has $a\le p<aD$. We first exclude all such matches with $a\le11$ for every choice of exchanges.

\paragraph{The previous occurrence.}
At column $j$, a letter with a previous occurrence has distance $L+d$ to its most recent one. The possible offsets $d$ are contained in a set $S_j$. Start with the following single entries in each column, indexed across by the residue of $k$ modulo three.
\[
\begin{array}{c|rrr}
j&0&1&2\\\hline
0&3&4&2\\
3&3&4&3\\
3i,\ i\ge2&4&4&4\\
3i+1&0&0&0\\
3i+2&-1&-1&-1
\end{array}
\]
Adjoin $2$ to $S_j$ and $S_{j+2}$ for each site $j$.

Indeed, a register can change only just before a row that prints it. Trace a printed letter to the register holding it before this row's exchanges. Its last printing there gives the previous occurrence, since every transfer also prints the transferred letter. If the required earlier row does not exist there is no predecessor. Without a swap a stationary register last appeared directly above. Column $3i+2$ finds its predecessor one column to the right in the preceding row, except at the repeated last column where it finds column zero of its own row. Column $3i$ for $i\ge2$ looks four columns to the left one row up. Column three looks at the preceding row's column zero, except when $k=3q+1$ where it looks at the final column two rows back. Column zero always skips the preceding row, reaching column $L-3,L-4,L-2$ two rows back in the three cases. We obtain these positions by subtracting one from each mobile index for every row that we trace back through the schedule. An exchange at $j$ sends the letter previously printed at column $j-2$ to $j$ and that previously printed at $j$ to $j+2$, both from one row up. This gives the added offset. In particular the minimum gap is $L-1=D$.

For instance, at column zero the preceding row would have to contain $-2,-3,-2$ respectively, all missing. Two rows back one finds $-3,-4,-3$, the odd entries $2q-3,2q-3,2q-1$. The exceptional column-three case asks first for the missing $-1$, then for the last occurrence of $-2$.

\paragraph{A finite test.}
Read columns cyclically modulo $L$. For $b\ge1$ set
\[
 U_0(j)=\varnothing,\qquad
 U_b(j)=\bigcup_{d\in S_j}
 \big(L+d+(\{0\}\cup U_{b-1}(j-d))\big).
\]
Here addition translates a set. This includes distances to any of the first $b$ predecessors. Suppose the second arm starts at column $j$. For direct and reversed matches respectively take $e=0,1$. Its letter at offset $i$ must travel back
\[
 p+e(2i-a+1)
\]
places. For $0\le i<a\le11$ this distance is positive and at most $aD+a-2<(a+1)D$. There are at most $a$ steps back. Thus
\begin{equation}\label{eq:test}
 [a,aD)\cap\bigcap_{0\le i<a}
 \big(U_a(j+i)-e(2i-a+1)\big)
\end{equation}
must contain $p$.

For $22\le k\le120$ the sets in~\eqref{eq:test} are empty by the exact finite calculation in Section~\ref{sec:example}.

\paragraph{Deleting six columns.}
For $k\ge121$ suppose there is a witness $p$ to~\eqref{eq:test}. Each matching distance is $b_iL+u_i$ for a walk of $1\le b_i\le a$ steps $j'\mapsto j'-d$, with offset sum $-11\le u_i\le44$. Two distances differ by at most $20$. Different step counts would give a difference at least $L-55\ge65$. Write the common count as $b$ and $p=bL+v$. The first and last distances give $-11\le v\le44$.

Put $\sigma=L-6M\in\{3,\ldots,8\}$. Between the first four and the last $\sigma+2$ columns lie $M-1$ identical six-column blocks starting at $6s-2$, $1\le s<M$. Their successive sets are
\[
 \{0,2\},\{-1\},\{2,4\},\{0\},\{-1\},\{4\}.
\]
Lift the walks starting at $j+i$ to integers. All vertices lie between $j-44$ and $j+21$. Since the resulting interval contains at most $66$ consecutive integers, the complementary cyclic arc contains at least $54$ columns. Discarding the end pieces of total length at most $14$ leaves at most two intervals of total length at least $40$. One contains a full block, since any $11$ consecutive interior columns do.

Delete this block. The remaining sets are exactly those for $k-6$, since $\sigma$ and the residue modulo three stay the same. Steps have size at most four so cannot jump the deleted block. The arm starts $j+i$ also remain consecutive, including at the wrap. Thus the walks keep their offsets at width $L'=L-6$. Put $p'=bL'+v$. Then $p'\ge L'-11\ge103>a$. If $b=a$, the original upper bound gives $v<-a$. If $b<a$, then $(a-b)L'-a\ge103>v$. Either way $p'<a(L'-1)$, giving a smaller witness. Repetition reaches the finite range, a contradiction.

\subsection{Recognizing the position of a long arm}\label{sec:long}
\paragraph{Fixed letters.}
Stationary registers outside the sites never exchange. Their letters identify individual columns. The fixed columns include $1,7,\ldots,6M+1$, then all further columns congruent to one modulo three. Every gap is at most six, since after $6M+1$ the gap back to column one is $\sigma$ and any intervening stationary columns are fixed. Hence any twelve consecutive positions contain consecutive fixed letters at distance $g$ with $1\le g\le6$. If their factor occurred in reverse, even at the same start, their columns would require $g\equiv-g\pmod L$, impossible as $2g<L$. A longer reversed arm would reverse a twelve-letter subfactor. For direct arms of length at least twelve, one fixed letter already forces $L\mid p$.

We next locate the row within a block by reserving a small set of mobile registers whose letters never change. Among $0,\ldots,c-1$ put in $H$ all numbers congruent to one modulo six, and also $c-2$ when $c\equiv1\bmod 6$. Do not exchange any $Z_z$ with $z\in H$. These indices avoid multiples of three, number $\lceil c/6\rceil$ and have cyclic gaps at most six. Indeed the final gap in the exceptional case splits into four and three.

Every twelve positions contain one of these fixed mobile letters. To prove this, delete stationary positions from the schedule and lift the mobile lists by adding $r(c-1)$ to the displayed entries for row $r$. This leaves their residues unchanged relative to the actual schedule. The lifted list is a suffix of the integers in order with disjoint adjacent pairs reversed. For $k=3q,3q+2$ each list begins with a singleton followed by the indicated pairs, and the next singleton continues the interval. For $k=3q+1$ the last entry of row $r$ and the first of row $r+1$ form the pair
\[
 (2q(r+1)-1,\ 2q(r+1)-2).
\]
The first row starts at the second member of such a pair.

Eight consecutive mobile entries contain six consecutive integers since a window cuts at most one pair at each end. Within a row the stationary columns are spaced by three. Across a boundary their gap is respectively two, three or four. So twelve positions have at least eight mobile entries unless there are five stationary entries. In this exception $k=3q$, and the four gaps of total length eleven force the window to begin and end with stationary positions. The first of its seven mobile entries begins a pair or is a singleton. Consequently only the right end can cut a pair, so the remaining six entries still cover six consecutive integers. Their residues meet $H$.

In equal arms of length at least twelve, the two copies of the fixed mobile letter must therefore occur in the same column. At each row step its scheduled subscript at that column decreases by one modulo $c$. Equality forces the row difference to be divisible by $c$, giving $p=dB$ for a positive integer $d$.

\paragraph{Two clocks.}
Use the first three nonmultiples of three outside $H$ for $C_4$ and the next four for $C_5$, in increasing order. There are enough because $\lfloor2c/3\rfloor-\lceil c/6\rceil$ has values $7,7,8,9,8,9$ for $15\le c\le20$ and increases by three on adding six to $c$. Let $V$ be the complement of $H\cup C_4\cup C_5$. It has size $c-\lceil c/6\rceil-7$ and contains all multiples of three in the chosen representatives. Thus it meets every three consecutive residues, including across zero, and $|V|\ge5$.

At the two sites
\[
 j_4=4,\qquad j_5=4+6\lfloor(L+6)/12\rfloor
\]
exchange exactly when the partner subscript is in $C_4,C_5$, respectively. These sites are distinct and legal since $12\le L+6<12M$ by $M\ge3$ and $\sigma\le8$. At every remaining site, use an infinite binary control word. In row order, from left to right, read the next bit if the partner subscript belongs to $V$. Exchange for a one. In all other cases leave the registers in place.

For $k=22$, $H=\{1,7,13\}$, $C_4=\{2,4,5\}$ and $C_5=\{8,10,11,14\}$. Site ten uses $Z_{6-r}$. The readings in Figure~\ref{fig:sites} are exactly the rows where this index belongs to $V=\{0,3,6,9,12\}$.

\paragraph{Why both clocks matter.}
At column $j_h$, $h=4,5$, the stationary register and the $h-1$ mobile registers in $C_h$ exchange only among themselves. Start just after row $r$ and follow them through the next $c$ rows. Each mobile partner in the group trades with the stationary register once, in the same order in every subsequent block starting at this phase. If the initial letters in that order, stationary first, are $(x_0,\ldots,x_{h-1})$, the result is $(x_{h-1},x_0,\ldots,x_{h-2})$. They are distinct. Thus the letter in column $j_h$ repeats after $dc$ rows exactly when $h\mid d$.

For example, after row zero in Figure~\ref{fig:sites}, column four trades in rows $12,13,15$ and column sixteen in rows $2,11,14,15$. Sampling both letters every fifteen rows gives the repeating sequences $(2,16,4,5)$ and $(10,20,11,14,8)$, respectively.

Any violation left has direct arms and $p=dB$, hence $a>dcL/D>dc$. If $d=1$ the arm meets at least one clock, as the larger cyclic gap between them is at most $L/2+3<c$ by rounding the formula for $j_5$ and using $c\ge2(L+1)/3$. Neither clock repeats after one block. If $d\ge2$, then $a>2c>L$, so both clocks repeat. This requires $20\mid d$.

\subsection{Reading the binary control}\label{sec:control}
The reading positions are periodic with period $B$, since the test for a data site depends only on its column and the row modulo $c$. Each of the $m$ data sites meets every partner once per $c$ rows, giving $F=m|V|$ readings in every $B$ positions. At position $n=rL+6s-2$ where a bit is read, compare $w_n$ with $w_{n-L}$ if $r>0$, or with $c+2s-1$ if $r=0$. These are the previous contents of the stationary register. Distinctness of the contents means a change occurs exactly when the bit is one. The prefix of length $uB$ therefore determines the first $uF$ bits.

For each $t\ge1$ put
\[
 \ell_t=4mt,\qquad s_t=20tF.
\]
Call a binary word admissible if no two equal factors of length $\ell_t$ begin $s_t$ places apart for any $t\ge1$. This applies to both finite and infinite words.

At the start of a match the preceding stationary value might lie outside the arm. Losing one row of readings removes this ambiguity.

If there is a violation, its arms are identical with spacing $20tB$ by the preceding section. Remove the first $L$ positions from each arm. Each remainder has length
\[
 a-L>(20tc/D-1)L>12tL
\]
since $c>2D/3$ and $40t/3-1>12t$. Each data site appears at least $12t$ times in consecutive rows there. Every three successive visits include a reading because the partner subscript walks backwards by one through the residues and $V$ meets every triple. The first remainder thus contains at least $4mt$ readings. Its first $\ell_t$ readings are consecutive in the control. If $T(n)$ counts readings strictly before $n$, periodicity gives
\[
 T(n+20tB)=T(n)+20tF
\]
even at a cut through a row. Both $n$ and $n-L$ now lie in the first arm, and the corresponding two positions lie in the second. Thus equal arms yield equal binary factors of length $\ell_t$ at distance $s_t$, contrary to admissibility. Together with the reversal exclusion, this proves that each infinite admissible control produces a good word.

\subsection{Counting prefixes that extend}\label{sec:growth}
Let $N_n$ count the admissible binary words of length $n$, with $N_0=1$. Start with the $2N_{n-1}$ possible one-bit extensions. A new forbidden pair must end at the last bit. For a specified $t$, deleting the second copy leaves an admissible word that determines the deleted suffix. Indeed $s_t\ge100mt>\ell_t$ puts the first copy entirely in the retained part. Hence
\[
 N_n\ge2N_{n-1}-
 \sum_{\substack{t\ge1\\s_t+\ell_t\le n}} N_{n-\ell_t}.
\]
Induct on $n$ to obtain $N_n\ge\beta N_{n-1}$ for $n\ge1$. Earlier instances bound each summand by $\beta^{1-\ell_t}N_{n-1}$, and the sum is empty at $n=1$. The total relative loss is at most
\[
 \sum_{t\ge1}\beta^{1-4mt}
 =\frac{\beta}{\beta^{4m}-1}
 <\frac{2}{5^m-1}\le2^{-m}.
\]
Here $\beta\ge3/2$, $(3/2)^4>5$ and $5^m-1\ge2^{m+1}$ by induction from $m=1$. This proves $N_n\ge\beta^n$.

For $m=1$ the loss estimate is $24/65$, leaving $17/130$ of the allowed $1/2$. The bound counts all finite branches, including those that may terminate.

Let $E_b$ count length-$b$ prefixes of infinite admissible controls, $b\ge1$. If a finite admissible prefix has extensions of unbounded length, one of its two children does too. Iteration gives an infinite extension, since each forbidden pair occupies finitely many positions. The finitely many nonextendible prefixes of length $b$ thus have a common finite bound on extension length. Choose $R\ge b$ beyond that bound. Every admissible word of length $R$ begins with one of the $E_b$ prefixes. In an admissible word of length $ub+R$, the first $u$ blocks of length $b$ each start an admissible factor of length $R$. Thus
\[
 \beta^{ub+R}\le N_{ub+R}\le E_b^u2^R.
\]
With $b$ fixed, $R$ is independent of $u$. Taking $u$th roots and letting $u$ grow gives $E_b\ge\beta^b$. In particular infinite admissible controls exist.

\begin{proof}[Proof of Lemma~\ref{thm:submultiplicative}]
Interpret $D$ as $\max(k-2,0)$ for the counting definition at small $k$. The suffix of a good word is good, because each prohibited configuration in a suffix would already occur in the word. The suffix need not start in the initial register state. Cutting a prefix after $n$ positions gives two counted prefixes that determine it, including when either is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth} and Corollary~\ref{thm:existence}]
Extend one control per counted binary prefix. Recovery of the first $uF$ bits from $uB$ letters yields $P_k(uB)\ge E_{uF}\ge\beta^{uF}$. By Lemma~\ref{thm:submultiplicative}, $P_k(n)^B\ge P_k(nB)\ge\beta^{nF}$. Taking $B$th roots gives the bound for every length. Infinite admissible controls give existence.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{thm:density}]
When $m\ge2$, $L=6m+12+\sigma\le16m$, and $|V|\ge c/3$ gives $F/B\ge1/48$. For $k=22,\ldots,27$, where $m=1$, the ratios in order are
\[
 \val{readings}/\val{block_len},\ 6/352,\ 6/368,\ 7/408,\ 8/450,\ 8/468.
\]
Only the first equals $1/63$ and all others exceed it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
Set $a_n=\log_2 P_k(n)$. This is finite and nonnegative, $a_0=0$ and the cutting lemma gives subadditivity. Fix $b\ge1$. Writing $n=ub+r$ with $0\le r<b$ gives $a_n\le ua_b+\max_{i<b}a_i$. Hence $\limsup a_n/n\le a_b/b$ for every $b$, proving convergence to the infimum. The growth and density bounds imply
\[
 h_k\ge (F/B)\log_2\beta\ge\log_2(3/2)/63 .
\]
As $k$ grows, $m/L\to1/6$, $|V|/c\to5/6$ and $\log_2\beta\to1$. Since $F/B=(m/L)(|V|/c)$, the lower bound on $h_k$ obtained from the construction therefore tends to $5/36$.
\end{proof}

\subsection{The threshold}\label{sec:threshold}
\begin{proof}[Proof of Corollary~\ref{thm:upper}]
Corollary~\ref{thm:existence} gives a word whose undirected powers all have exponent at most $\alpha_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
We prove the lower bound of Currie and Mol~\cite[Theorem~3]{cm21} using only arms of length one and two. Suppose a right-infinite word has no power with $p\le Da$. Equal letters are more than $k-2$ apart. No consecutive pair can return in either order at a spacing between two and $k$, since $k\le2D$.

Suppose $w_{i+1}=w_{i+k}$ for some $i\ge0$. The $k-1$ letters at $i+1,\ldots,i+k-1$ are distinct. The letter $w_i$ can occur there only at $i+k-1$, which would repeat the pair at $i$ directly. The letter $w_{i+k+1}$ differs from $w_{i+1}$ because the latter equals $w_{i+k}$. It could otherwise occur there only at $i+2$, which would repeat the pair at $i+1$ directly. Both outside letters therefore equal the unique missing letter. This reverses the pair at $i$ at distance $k$, a contradiction.

Hence after deleting position zero, every $k$ successive letters are distinct. Sliding this window by one forces the incoming letter to be the outgoing letter. The suffix has period $k$. In particular $w_1w_2=w_{1+k}w_{2+k}$ repeats a pair too soon. Every infinite word thus has a power of exponent at least $\alpha_k$, so an avoidable $r$ even satisfies $r>\alpha_k$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:threshold}]
The lower bound applies to all the alphabets in question. For $k\ge22$ use Corollary~\ref{thm:upper}. For $4\le k\le21$ the assumed word gives the same interval $(\alpha_k,2]$ of avoidable exponents. Since $\alpha_k<2$, that interval has infimum $\alpha_k$.
\end{proof}

\section{Finite checks and a decoding example}\label{sec:example}
For $22\le k\le120$ all $\val{intersections}$ intersections are empty. To reproduce the check, at each $L=21,\ldots,119$ initialize every set to empty. For $a=1,\ldots,11$ form the new sets simultaneously by the recurrence. For each $j,e$ start with
\[
 Q=\{x+e(a-1)\mid x\in U_a(j)\}\cap[a,aD).
\]
For $i=1,\ldots,a-1$ keep just those $p\in Q$ with $p+e(2i-a+1)\in U_a(j+i)$. Test that $Q$ is empty. This makes $22\sum_{L=21}^{119}L$ tests, counting both orientations even for single letters. In the accompanying program we independently recover these shifts by tracing each register in the third row back to its preceding occurrence, including a possible occurrence in that same row. Lean uses integer masks for the finite calculation. Independent choices of offsets may enlarge the sets but cannot hide a match.

For example, at $k=22$, $t=1$, a spacing of $6300$ requires at least $316$ letters per arm. Discarding $21$ leaves at least $295$, enough to recover four consecutive bits at distance one hundred. The program follows both clock letters through their joint return from every starting row of a block. It also reads back an alternating sample of bits. These traces illustrate decoding. The counting argument supplies infinite admissible controls.

The main count includes three theorems and three corollaries. The abstract count also includes the supporting lemmas on density and cutting prefixes.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Undirected\penalty5000{}Threshold} ($152$ audited declarations in the sealed snapshot, plus $18$ generated lemmas) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via UndirectedThreshold/receipt.json): 6 of 6 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($15$ definitions, $8$ theorem signatures), $6$ of $6$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1904-10029-the-undirected-repetition-thres-synthesis}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Lemma~\ref{thm:density}: Density & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}density} \\
Lemma~\ref{thm:submultiplicative}: Cutting prefixes & Lean Kernel & \texttt{Undirected\allowbreak{}Threshold.\allowbreak{}submultiplicative} \\
Theorem~\ref{thm:growth}: Growth & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}growth} \\
Corollary~\ref{thm:existence}: Existence & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}existence} \\
Theorem~\ref{thm:entropy}: Entropy & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}entropy} \\
Corollary~\ref{thm:upper}: Upper bound & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}upper} \\
Theorem~\ref{thm:lower}: Lower bound & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}lower} \\
Corollary~\ref{thm:threshold}: Threshold & Lean Kernel & \texttt{Undirected\penalty5000{}Threshold.\allowbreak{}threshold} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior work and open questions}\label{sec:prior}
Currie and Mol used a periodic three-letter coordinate to exclude long reversals~\cite[Theorem~1]{cm19}. Their later construction bounds reversible factors via a ternary encoding~\cite[Lemma~4 and Theorem~5]{cm21}. In their Lemma~4, the encoded pattern $1231$ forces the reversed factor to contain $312$ or $322$ in its encoding. Their construction rules out both patterns. Here we reserve fixed letters within the same alphabet. One kind of fixed letter eliminates long reversals and the other locates the row within its block.

The ordinary threshold problem has a different spacing rule. For $k\ge5$ the ordinary threshold is $k/(k-1)<\alpha_k$ and only equal arms count. Neither finite avoidance condition implies the other. In $1\,2\,\cdots\,(k-2)\,1$ the single repeated letter attains $\alpha_k$, allowed here but too large for an ordinary threshold word. Conversely, $1\,2\,\cdots\,k\,2\,1$ has no repeated ordered pair and its two repeated letters have gaps $k+1$ and $k-1$. It meets the ordinary bound, yet its end pairs are reversals at distance $k<2(k-2)$. These finite examples say nothing about extendibility.

Shur and Gorbunova approximate ordinary growth rates from above by regular languages~\cite{sg10}. They conjecture that the exponential base tends to about $1.242$. Their Theorem~1.1 records that two-sided extendibility preserves the growth rate of a factorial language. Our block argument gives a bound for each prefix length. Kolpakov and Rao~\cite{kr11} weight extensions by a matrix eigenvector and subtract forbidden suffixes. For $5\le k\le10$ they obtain lower bounds on the ordinary base, including $1.239287$ at $k=10$.

Currie, Mol and Rampersad~\cite[Theorem~2]{cmr20} prove exponential growth for every $k\ge27$ by excluding kernel repetitions before decoding. For $k\ge33$ their construction gives a bit per four input letters, each expanded to $(k-1)(\lfloor k/2\rfloor+1)$ letters. The resulting lower bound in bits per letter tends to zero. Here the fraction of letters carrying a control bit tends to $5/36$ and the entropy per control bit tends to one. These bounds concern different languages.

For even $k$ from $12$ through $26$, Gruznov's preprint~\cite[Theorem~1]{gr26} reports at least $2^{n/2500}$ ordinary threshold words of length $n$ in which every factor attaining the threshold has least period $k-1$. Each occurrence of a letter of a $27$-letter threshold word admits four binary blocks before Pansiot decoding. Our choices exchange letters within a row. The clocks restrict which distances can threaten the exponent bound, so the binary control need exclude matches only at those distances.

In the two publisher abstracts we consulted, Shur describes local resampling and entropy compression for ordinary and undirected powers~\cite{shur23,shur24}, with avoidance of exponent $1+1/d$ over $d+O(1)$ letters. At $d=k-2$ we have exactly $d+2$ letters and allow equality. The counting argument here deletes a forced suffix in a binary word at a prescribed distance. Its estimates leave open both the optimal entropy and whether a similar exponential bound holds on the smaller alphabets.

\section{Data availability, reproducibility and use of AI}
The accompanying material includes the Lean 4 proofs, the figure scripts, \texttt{compute.py} for the finite intersections and the reference ledger. Lean 4 checks 8 of 8 comparison statements. The sealed snapshot lists $170$ public names: the $152$ declarations that \texttt{Verify.lean} queries explicitly, and $18$ that Lean generates, namely $17$ equation and congruence lemmas and the recursor \texttt{Row.\allowbreak{}Trail.\allowbreak{}brec\penalty5000{}On} of an inductive predicate. The statement for all $k\ge4$ takes the small-alphabet construction of Currie and Mol~\cite[Theorem~5]{cm21} as a hypothesis. The lower bound is proved within the development. The independent Palomar comparison has not been performed. AI systems developed and checked the arguments, formalized the proofs and prepared this manuscript. No human mathematician has yet refereed the proof.


\begin{thebibliography}{9}
\bibitem{cm19}
J.~D. Currie and L. Mol,
\href{https://doi.org/10.1007/978-3-030-28796-2_11}{The undirected repetition threshold},
\emph{Combinatorics on Words}, WORDS 2019, Lecture Notes in Computer Science, 145--158.
\href{https://arxiv.org/abs/1904.10029v2}{arXiv:1904.10029v2}.

\bibitem{cm21}
J.~D. Currie and L. Mol,
\href{https://doi.org/10.1016/j.tcs.2021.03.010}{The undirected repetition threshold and undirected pattern avoidance},
\emph{Theoret. Comput. Sci.} \textbf{866} (2021), 56--69.
\href{https://arxiv.org/abs/2006.07474v1}{arXiv:2006.07474v1}.

\bibitem{sg10}
A.~M. Shur and I.~A. Gorbunova,
\href{https://doi.org/10.1051/ita/2010012}{On the growth rates of complexity of threshold languages},
\emph{RAIRO Theor. Inform. Appl.} \textbf{44} (2010), 175--192.

\bibitem{kr11}
R. Kolpakov and M. Rao,
\href{https://doi.org/10.1016/j.tcs.2011.08.006}{On the number of Dejean words over alphabets of 5, 6, 7, 8, 9 and 10 letters},
\emph{Theoret. Comput. Sci.} \textbf{412} (2011), 6507--6516.
\href{https://arxiv.org/abs/1105.3116v1}{arXiv:1105.3116v1}.

\bibitem{cmr20}
J.~D. Currie, L. Mol and N. Rampersad,
The number of threshold words on $n$ letters grows exponentially for every $n\ge27$,
\emph{J. Integer Seq.} \textbf{23} (2020), Article 20.3.1.
\href{https://arxiv.org/abs/1911.05779v1}{arXiv:1911.05779v1}.

\bibitem{gr26}
M. Gruznov,
Pure threshold words and Ochem's exponential growth conjecture,
preprint (2026).
\href{https://arxiv.org/abs/2612.29453v1}{arXiv:2612.29453v1}.

\bibitem{shur23}
A.~M. Shur,
\href{https://doi.org/10.1007/978-3-031-33264-7_18}{Approaching repetition thresholds via local resampling and entropy compression},
\emph{Developments in Language Theory}, DLT 2023, Lecture Notes in Computer Science, 219--232.

\bibitem{shur24}
A.~M. Shur,
\href{https://doi.org/10.1007/s00224-024-10187-7}{Non-constructive upper bounds for repetition thresholds},
\emph{Theory Comput. Syst.} \textbf{68} (2024), 1487--1511.
\end{thebibliography}
\end{document}